\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{array,microtype,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Galois supports and sharp section bounds}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Galois Supports of Open Subsets and Sharp Section Bounds},
  pdfkeywords={Galois actions, perverse sheaves, Betti numbers, matroids}}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{nequal}{2260}
  \pdfglyphtounicode{uniontext}{22C3}
  \pdfglyphtounicode{intersectiontext}{22C2}
  \pdfglyphtounicode{uniondisplay}{22C3}
  \pdfglyphtounicode{summationdisplay}{2211}
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{circleplusdisplay}{2A01}
  \pdfglyphtounicode{circleplustext}{2295}
  \pdfglyphtounicode{mapsto}{21A6}
  \pdfglyphtounicode{arrowhookleft}{21AA}
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenrightBig}{0029}
  \pdfglyphtounicode{parenleftbigg}{0028}
  \pdfglyphtounicode{parenrightbigg}{0029}
  \pdfglyphtounicode{parenleftBigg}{0028}
  \pdfglyphtounicode{parenrightBigg}{0029}
  \pdfglyphtounicode{tfm:txsyb/A}{1D538}
  \pdfglyphtounicode{tfm:txsyb/C}{2102}
  \pdfglyphtounicode{tfm:txsyb/D}{1D53B}
  \pdfglyphtounicode{tfm:txsyb/F}{1D53D}
  \pdfglyphtounicode{tfm:txsyb/P}{2119}
  \pdfglyphtounicode{tfm:txsyb/Q}{211A}
  \pdfglyphtounicode{tfm:txsyb/Z}{2124}
  \pdfglyphtounicode{tfm:txsy/C}{1D49E}
  \pdfglyphtounicode{tfm:txsy/D}{1D49F}
  \pdfglyphtounicode{tfm:txsy/H}{210B}
  \pdfglyphtounicode{tfm:txsy/K}{1D4A6}
  \pdfglyphtounicode{tfm:txsy/M}{2133}
  \pdfglyphtounicode{tfm:txsy/N}{1D4A9}
  \pdfglyphtounicode{tfm:txsy/S}{1D4AE}
  \pdfglyphtounicode{tfm:txsy/T}{1D4AF}
  \pdfglyphtounicode{tfm:txsy/U}{1D4B0}
\fi
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\A}{\mathbb A}
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\ol}{\overline}

\newcommand{\G}{\Gamma_k}
\newcommand{\cM}{\mathcal M}
\newcommand{\cS}{\mathcal S}
\newcommand{\cC}{\mathcal C}
\newcommand{\cD}{\mathcal D}
\newcommand{\lk}{\overline{k}}
\newcommand{\pH}{{}^p\!{\mathcal H}}
\newcommand{\DD}{\mathbb D}
\newcommand{\RG}{R\Gamma}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Frob}{Frob}
\DeclareMathOperator{\codim}{codim}
\newcommand{\cx}{c_{\rm o}}
\newcommand{\cc}{c_{\rm c}}
\newcommand{\cm}{c_{\rm max}}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}

\begin{document}
\title{Galois Supports of Open Subsets\\and Sharp Section Bounds}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
Let \(V\subseteq\A^N\) be defined over a perfect field by equations of degree at most \(d\ge1\). We construct a canonical collection of geometric subvarieties of total degree at most \(2(24d+12)^N\). For each open subset, the members meeting it detect exactly the Galois elements fixing a scheme point of the open. The collection is minimal when opens over finite extensions are allowed. To prove the degree bound we determine the largest possible sum of the complexities of the simple perverse constituents of a complex with prescribed total Betti numbers on general linear sections. For support dimension \(m\) the optimal uniform factors are \(2m+1\) on affine space and \(2m^2+2m+1\) on projective space. We bound ordinary Betti numbers and prove that the least Galois degree controlling representability over prime fields grows doubly exponentially in the worst case at fixed matroid rank \(r\ge3\). Finally, the full set of simple supports detects common fixed points of subgroups through dimension two. A geometrically connected threefold over \(\Q\) shows that the dimension bound is sharp.
\end{abstract}

\smallskip
\noindent\textbf{Keywords.} Galois actions, perverse sheaves, affine sections, Betti numbers, rational points, matroid representability.

\section{Introduction}

Suppose a system of polynomial equations is fixed and one is free to add inequations. How much information about its solutions modulo primes can be prepared before any of the inequations are specified? Even on the affine line, removing finitely many points can make the Betti numbers arbitrarily large. Yet a fixed nonempty open of the line has a point over every sufficiently large finite field of good reduction. For a singular variety the arithmetic can depend on intersections of components as well as on the components themselves.

Let \(k\) be a perfect field, let \(\lk\) be an algebraic closure, and write \(\G=\Gal(\lk/k)\). For a finite-type \(k\)-scheme \(U\) define its \emph{Galois support} by
\[
 \cC_k(U)=\{\sigma\in\G:\ \sigma x=x\text{ for some }x\in |U_{\lk}|\}.
\]
Here \(x\) is a point of the underlying topological space. In particular, a geometrically irreducible variety contributes its generic point even if it has no \(k\)-point. Over \(\Q\) membership of \(\Frob_p^a\) in this set tests solubility over \(\F_{p^a}\) for all sufficiently large primes \(p\), simultaneously for all \(a\ge1\) (Proposition~\ref{p:frob}).

Consider the two conjugate lines \(x^2-by^2=0\) over \(\Q\), with \(b\) a nonsquare. An element interchanging the lines fixes the origin. Removing just that point removes the element from the support. Any test recording only the two components misses the change.

\subsection{One collection for every open}

Let \(\cM_\sigma(V)\) consist of the inclusion-maximal nonempty irreducible closed subvarieties of \(V_{\lk}\) stable under \(\sigma\). Put
\[
                  \cM(V)=\bigcup_{\sigma\in\G}\cM_\sigma(V).
\]
Degree means the degree of the projective closure in the given embedding. Subvarieties are reduced.

\begin{theorem}\label{t:open}
Let \(V\subseteq\A^N_k\) be cut out by any number of polynomials of degrees at most \(d\ge1\). Then \(\cM(V)\) is a finite \(\G\)-set and
\begin{equation}\label{e:B}
          \sum_{Z\in\cM(V)}\deg Z\ \le\ B(N,d):=2(24d+12)^N.
\end{equation}
For every algebraic extension \(k\subseteq K\subseteq\lk\), every open \(U\subseteq V_K\) and every \(\sigma\in\Gamma_K\),
\begin{equation}\label{e:test}
 \sigma\in\cC_K(U)
 \quad\Longleftrightarrow\quad
 \exists Z\in\cM(V)\quad \sigma Z=Z,\quad Z\cap U_{\lk}\ne\varnothing .
\end{equation}
Any finite collection of irreducible closed subvarieties satisfying \eqref{e:test} for all finite \(K/k\) and all such opens contains \(\cM(V)\).
\end{theorem}

A finite Galois-stable stratification into irreducible pieces already gives a qualitative test by taking the closures of the strata. The issue is to bound the total degree without measuring any removed set. We find \(\cM(V)\) inside the simple supports of the constant complex by a trace at a single geometric stalk. We then estimate those supports on a general affine flag.

\subsection{Sharp section bounds}

Work over an algebraically closed field with \(\Lambda=\overline{\Q}_\ell\), where \(\ell\) is invertible in the field. For a bounded constructible complex \(A\) on \(\A^N\) let \(\cx(A)\) and \(\cc(A)\) be the largest ordinary and compactly supported total Betti numbers, respectively, on general affine linear sections, including \(\A^N\) itself. Write \(\cm(A)=\max\{\cx(A),\cc(A)\}\). On \(\PP^N\) use general projective linear sections and denote the corresponding maximum by \(c(A)\).

Let \(P\) run with multiplicities through the simple constituents of all middle perverse cohomology objects of \(A\). Write \(Z_P\) for the closed support of \(P\) and \(r_P\) for its generic rank on \(Z_P\).

\begin{theorem}\label{t:comparison}
Let \(m\) be the dimension of the closed support of a nonzero \(A\).
On affine space,
\begin{equation}\label{e:comparison}
 \sum_P r_P\deg Z_P
 \ \le\ \sum_P\cm(P)
 \ \le\ (2m+1)\min\{\cx(A),\cc(A)\}.
\end{equation}
On projective space,
\begin{equation}\label{e:pr}
 \sum_P c(P)\le(2m^2+2m+1)c(A),\qquad
 \sum_P r_P\deg Z_P\le\max\{1,4m\}c(A).
\end{equation}
The factors on the right are optimal even for perverse \(A\).
\end{theorem}

There is an exact result before taking maxima over sections. For example, if \(q_i\) is the ordinary Betti sum in codimension \(i\), the largest possible value of \(\sum_P\cm(P)\) for these data is
\(q_0+2(q_1+\cdots+q_m)\). The same complex maximizes the sum of the rank-weighted degrees. Theorem~\ref{t:profiles} gives all three versions. Keeping the sections separate in Theorem~\ref{t:flag} also gives \eqref{e:B} and the following estimate without a factor growing linearly in \(N\).

\begin{corollary}\label{c:ordinary}
For \(V\) as in Theorem~\ref{t:open}, one has
\[
      \sum_j\dim_\Lambda H^j(V_{\lk},\Lambda)\le B(N,d).
\]
\end{corollary}

The exponent of \(d\) here and in \eqref{e:B} is necessary. We do not assert that the numerical base \(24d+12\) is optimal.

\subsection{Arithmetic consequences}

For a matroid \(M\) representable in characteristic zero, let \(L_M\) be the least finite Galois extension of \(\Q\) for which membership in
\[
             \{p:M\text{ is representable over }\F_p\}
\]
is determined, up to finitely many exceptions, by the Frobenius conjugacy class of \(p\). Let \(\kappa_M\) be the least degree of a nonzero integral polynomial in one variable whose solubility modulo \(p\) gives these same answers up to finitely many exceptions.

\begin{theorem}\label{t:mat}
Fix \(r\ge3\). Among characteristic-zero representable matroids of rank \(r\) on at most \(n\) elements,
\[
  \max_M\kappa_M=\exp(\Theta_r(n)),\qquad
  \log\log\left(\max_M[L_M:\Q]\right)=\Theta_r(n).
\]
Both growth rates hold even within the simple three-connected matroids.
\end{theorem}

The same family gives both lower bounds, attaining \([L_M:\Q]=\kappa_M!\). The upper bounds apply to realization spaces of arbitrary dimension. In Section~\ref{s:group} we return to the pointwise nature of \eqref{e:test}. The full collection of simple supports detects a common fixed point for any subgroup in dimensions at most two. A union of linear spaces descended to \(\Q\) shows that detection can fail for the full Galois group in dimension three. The distinction between that full collection and \(\cM(V)\) matters even for curves.

\subsection{Relation to previous work}

Serre \cite[Theorem~7.17 and Lemmas~7.18--7.19]{Serre} relates prime sets of solubility to univariate polynomials and permutation characters, including the adjustment of finitely many primes. See also J\"arviniemi \cite{Jar}. Loughran, Skorobogatov and Smeets \cite[Definitions~2.1, 2.2 and~2.10]{LSS} study splitting and pseudo-splitting through components of multiplicity one. Here a fixed point may occur on any stratum. We bound both the size of a testing set and the degree of its controlling field uniformly as one removes closed subsets.

Sawin, with Forey, Fres\'an and Kowalski, proves a general constituent bound with an implied constant depending on the embedding dimension \cite[Theorem~6.15]{SFFK}. Proposition~7.1 there compares ordinary cohomology with complexity, and the explicit estimate of Theorem~8.1 concerns tensor products (numbering of the arXiv version). For \(\A^N\hookrightarrow\PP^N\) their complexity is \(\cc\), since the complex is extended by zero before taking projective sections. We determine exact bounds for prescribed section data in the two standard embeddings.

The proof uses the affine Lefschetz method of \cite{Katz,DCM}. For bounds on individual Betti numbers from Lefschetz filtrations see also \cite[Theorem~3.6]{Cisinski}. Wan and Zhang \cite[Corollary~1.1.4]{WZ} supply the compactly supported estimate. Zhang \cite[Theorem~2]{Zhang} established the order \(O_N(d^N)\) for ordinary cohomology. Our bound has singly exponential dependence on \(N\) for fixed \(d\).

\section{From a fixed point to an irreducible support}\label{s:trace}

Let \(X=(V_{\lk})_{\rm red}\) and write \(\cS_\ell(V)\) for the distinct closed supports of the simple constituents of \(\Lambda_X\) in the sense of Section~1. The closed support is the closure of the nonzero stalk locus. We use finite length of the perverse heart and the description of simple objects as intermediate extensions of shifted irreducible local systems \cite[Theorem~4.3.1]{BBD}. Thus the members of \(\cS_\ell(V)\) are irreducible. Closed pushforward to affine space preserves these objects and supports. The Galois action permutes the supports by exact transport of the perverse category. The action on this finite set is continuous since the equations of each member descend to a finite extension.

\begin{lemma}\label{l:trace}
If \(\sigma\in\G\) fixes a scheme point \(x\in X\), some member of \(\cS_\ell(V)\) through \(x\) is stable under \(\sigma\).
\end{lemma}
\begin{proof}
Extend the automorphism of \(\kappa(x)\) induced by \(\sigma\) to an algebraic closure. We use this one lift throughout the filtration. It identifies the transported geometric stalk functor at \(\bar x\) with the original one. For a complex \(D\) with a transport isomorphism we may therefore form
\[
            \sum_a(-1)^a\Tr\big(\sigma\mid H^a(D_{\bar x})\big).
\]
Transport is \(\Lambda\)-linear. The trace is additive in compatible triangles by the long exact sequence. For the constant complex with its canonical transport the trace is one, regardless of the lift chosen at \(x\).

Apply additivity to the functorial perverse truncation triangles. In each perverse cohomology object take its socle, the sum of all simple subobjects, and repeat on the quotient. This gives a finite filtration preserved by transport, since exact equivalences preserve the socle. In each semisimple layer group the isotypic summands by their closed supports. Transport permutes the resulting blocks.

A cycle of blocks of length greater than one has zero trace in every stalk cohomology degree, since all its diagonal blocks are zero. A support missing \(x\) contributes nothing. In the absence of a stable support through \(x\), additivity would therefore give trace zero on the constant complex. This contradicts the preceding computation.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:open} apart from the degree bound]
The generic point of any \(\sigma\)-stable irreducible closed subset is fixed. Applying Lemma~\ref{l:trace} there shows that this subset is contained in a \(\sigma\)-stable member of \(\cS_\ell(V)\). In particular,
\begin{equation}\label{e:intrinsic}
       \cM_\sigma(V)=\{\text{maximal members of }\cS_\ell(V)^\sigma\}.
\end{equation}
Thus \(\cM(V)\) is finite, Galois-stable and independent of the auxiliary prime. A fixed point of an open has a stable closure in \(X\), contained in a maximal one by the dimension bound. Conversely a stable irreducible closed set meeting the open has its fixed generic point there. This proves \eqref{e:test} over every indicated field.

Let \(\mathcal T\) be a competing finite collection and suppose \(Z\in\cM_\sigma(V)\) is missing. No \(\sigma\)-stable \(T\in\mathcal T\) can contain \(Z\). Their union is closed and misses the generic point of \(Z\). Its complement descends to a finite extension \(K/k\) with \(\sigma\in\Gamma_K\). Indeed the stabilizer of the union is open and contains \(\sigma\), so one can take its fixed field by Galois descent. Normality of the stabilizer is unnecessary. This open contradicts the test for \(\mathcal T\).
\end{proof}

\begin{example}\label{ex:three}
Testing only opens over \(k\) need not force the full collection. Over \(\Q\) take the union of the three lines
\[
               X+\alpha Y+\alpha^2=0,\qquad \alpha^3=2.
\]
They are permuted by \(S_3\), meet pairwise and have no common point by the Vandermonde determinant. Each transposition fixes both the third line and the intersection of the two exchanged lines. Both are maximal stable irreducible closed subsets. Every nonempty rational open meets all three lines by transitivity. A three-cycle fixes no scheme point, since a fixed point would lie on all three lines. Thus the three lines suffice over \(\Q\) alone. Over the field of the third line one can delete that line and still retain the fixed intersection.
\end{example}

\section{General sections and simple constituents}\label{s:flag}

All fields in this section are algebraically closed. We work in the bounded constructible \(\ell\)-adic derived category. We denote middle perverse cohomology by \(\pH^a\) and Verdier duality by \(\DD\). For a complex of vector spaces write \(\norm{D}=\sum_a\dim H^a(D)\). On an affine space \(E\), set
\[
 b(E,D)=\norm{\RG(E,D)},\qquad b^c(E,D)=\norm{\RG_c(E,D)}.
\]
A general section means a choice in a dense open of the appropriate parameter space. In computing a finite number of Betti sums one may use a common general flag. Indeed the incidence projection and constructibility, with generic base change for ordinary direct image, give constant dimensions over a dense open.

Some conditions depend on factors that become known only after earlier restrictions. To accommodate them, pull all prescribed general section conditions back to a common dense open of the full flag variety. Forgetting the last members of a flag is a smooth surjection, hence an open map. At each step there is therefore a nonempty open of choices that still admit completion to a flag in the prescribed open. Intersect it with the dense opens for the finitely many sheaves and their duals known at that step. This procedure works over any algebraically closed field.

\subsection{Two tests on one hyperplane}

Write \(i:H\hookrightarrow E\) for a general affine hyperplane and \(j:O=E\setminus H\hookrightarrow E\) for the complementary immersion. In dimension zero take \(H=\varnothing\). Define
\[
 T(D)=\RG(E,j_!j^*D),\qquad
 T_c(D)=\RG_c(E,Rj_*j^*D).
\]

\begin{lemma}\label{l:tests}
For a finite list of complexes \(D\) one can choose \(H\) so that both tests are concentrated in degree zero on every simple perverse constituent \(P\) of those complexes. For each \(D\), counting constituents with multiplicity, one has
\begin{align}
 w(D):=\norm{T(D)}=\norm{T_c(D)}
   &=\sum_P\dim H^0(T(P)),\label{e:w}\\
 w(D)&\le\min\{b(E,D)+b(H,i^*D),\ b^c(E,D)+b^c(H,i^*D)\}.
 \label{e:wbound}
\end{align}
\end{lemma}
\begin{proof}
For perverse \(P\), Deligne's weak Lefschetz theorem for the quasi-finite inclusion \(E\hookrightarrow\PP^{\dim E}\) gives an isomorphism
\[
            H^a(E,P)\longrightarrow H^a(H,i^*P)
\]
for \(a<-1\) and an injection for \(a=-1\) \cite[Corollary~A.5]{Katz}. Localization gives vanishing of \(H^a(T(P))\) for \(a<0\). For \(a>0\) apply Artin vanishing on \(E\) to the perverse sheaf \(j_!j^*P\), using affineness of \(j\) \cite[Sections~4.1--4.2]{BBD}. Verdier duality identifies \(T_c(P)\) with the dual of \(T(\DD P)\). Take the hyperplane general for the duals as well.

The dimensions in degree zero agree. In fact, Laumon's equality of Euler characteristics \cite{Laumon} applied on \(E\), then \(O\), then \(E\) gives
\[
 \chi(T(P))=\chi_c(O,j^*P)=\chi(O,j^*P)=\chi(T_c(P)).
\]
We need only the equality of dimensions. By concentration, both degree-zero tests are exact on successive extensions of the selected constituents. In the spectral sequence from perverse truncation, the terms \(H^a(T(\pH^b D))\) vanish off \(a=0\), and likewise for \(T_c\). This proves \eqref{e:w} without a semisimplicity assumption.

For \eqref{e:wbound} use the two triangles
\[
 j_!j^*D\longrightarrow D\longrightarrow i_*i^*D\xrightarrow{+1},
 \qquad
 i_*Ri^!D\longrightarrow D\longrightarrow Rj_*j^*D\xrightarrow{+1}.
\]
The first is used with ordinary cohomology and the second with compact supports. In the second we use generic purity
\begin{equation}\label{e:purity}
                     Ri^!D\simeq i^*D[-2](-1).
\end{equation}
For clarity, the incidence proof of \cite[Lemma~3.2]{WZH} works over any algebraically closed field. Let \(S\) parametrize affine hyperplanes, \(h:I\hookrightarrow E\times S\) be the incidence variety and \(\pi:E\times S\to E\) the projection. The smooth maps \(\pi h,\pi\) have relative dimensions \(\dim S-1,\dim S\). Smooth purity and composition for exceptional inverse images give \(Rh^!\pi^*D\simeq h^*\pi^*D[-2](-1)\). For the complementary immersion, generic base change for direct image \cite[Finitude, Cor.~2.9]{SGA} allows restriction of its localization triangle to a general fiber over \(S\), giving \eqref{e:purity}. The zero-dimensional case of the lemma is immediate.
\end{proof}

\subsection{Additivity down a flag}

Choose successive general affine sections
\[
 E_0=\A^N\supset E_1\supset\cdots\supset E_N,\qquad
 \codim E_i=i,\qquad E_{N+1}=\varnothing .
\]
Write \(b_i(D)=b(E_i,D|_{E_i})\) and \(b_i^c(D)=b^c(E_i,D|_{E_i})\). Thus \(\cx(D)=\max_i b_i(D)\), and similarly for \(\cc\). Set \(w_i(D)=w(D|_{E_i}[-i])\) for the step from \(E_i\) to \(E_{i+1}\).

\begin{theorem}[Affine flag inequality]\label{t:flag}
For \(A\) as in Theorem~\ref{t:comparison} and \(b_i=b_i(A),\ b_i^c=b_i^c(A)\),
\begin{align}
 \max\left\{\cm(A),\sum_P\cm(P)\right\}
    &\le \sum_{i=0}^m w_i(A)\notag\\
    &\le \sum_{i=0}^m\min\{b_i+b_{i+1},\, b_i^c+b_{i+1}^c\}.
 \label{e:flag}
\end{align}
Moreover \(r_P\deg Z_P\le\min\{\cx(P),\cc(P)\}\) for every \(P\).
\end{theorem}
\begin{proof}
For each individual step, the shifted restriction \(i^*[-1]\) takes the finitely many perverse sheaves under consideration to perverse sheaves. Indeed the supports of the ordinary cohomology sheaves meet a general hyperplane properly or are missed, giving the perverse support inequalities. Apply the same argument to the dual and use \eqref{e:purity} for the cosupport inequalities. In fact, \(\mathbb D_H(i^*P[-1])\simeq i^*(\mathbb D_E P)[-1](-1)\). On a chosen composition filtration, each short exact sequence therefore restricts, with the shift, to a short exact sequence.

Restrict also the perverse truncation tower. Its successive pieces remain in their respective perverse degrees, so the restricted tower computes the perverse cohomology after shifted restriction. Iterating shows that the \(P|_{E_i}[-i]\) give a filtration of the corresponding perverse cohomology objects of \(A|_{E_i}[-i]\). They may vanish or split further. Refining each filtration and choosing the next hyperplane for all the resulting factors, Lemma~\ref{l:tests} gives
\begin{equation}\label{e:wi}
                       w_i(A)=\sum_P w_i(P).
\end{equation}

The two triangles in the lemma also give, for \(D=A\) or \(P\),
\[
 b_i(D)\le w_i(D)+b_{i+1}(D),\qquad
 b_i^c(D)\le w_i(D)+b_{i+1}^c(D).
\]
Each \(Z_P\) lies in the closed support of \(A\), by perverse exactness of restriction to its open complement. Hence the chosen sections of codimension \(>m\) miss all these supports. Recursion bounds each of \(b_j(D),b_j^c(D)\) by \(\sum_{i\ge j}w_i(D)\). Apply this first to \(A\), then to each \(P\) and sum using \eqref{e:wi}. The other half of \eqref{e:flag} follows from \eqref{e:wbound}.

If \(s=\dim Z_P\), a general \(E_s\) meets \(Z_P\) in \(\deg Z_P\) distinct points of its smooth lisse locus. Indeed the projective section avoids the boundary and the exceptional locus of smaller dimension, and is transverse on the smooth open. Thus \(b_s(P)=b_s^c(P)=r_P\deg Z_P\).
\end{proof}

\subsection{Exact bounds for prescribed section dimensions}

Write \(a_i(A)\) for the total Betti number on a general projective section of codimension \(i\). All section sequences are extended by zero. In each of the three settings the last nonzero entry of a nonzero complex has index \(m\). Indeed, a general section of codimension \(m\) meets the top-dimensional supports in finitely many points with nonzero stalk cohomology, and a general section of larger codimension misses the support.

\begin{theorem}\label{t:profiles}
Fix \(N\ge m\ge0\) and any sequence \(q=(q_0,\ldots,q_m)\) of nonnegative integers with \(q_m>0\). Put \(q_i=0\) for \(i>m\). Define
\begin{align*}
 L(q)&=q_0+2\sum_{i=1}^m q_i,\\
 R(q)&=q_0+4\sum_{i=1}^m i q_i,\qquad
 D(q)=q_0+3q_1+4\sum_{i=2}^m q_i .
\end{align*}
In each row of the table prescribe just the indicated sequence of \(A\). The two entries to its right are the exact maxima over all such complexes.
\[
\renewcommand{\arraystretch}{1.20}\begin{array}{c|c|c}
 \text{Prescribed data} & \text{Sum of constituent complexities} &
                    \text{Rank-weighted degree}\\ \hline
 \A^N,\ (b_i)=q & \max\sum_P\cm(P)=L(q)&\max\sum_P r_P\deg Z_P=L(q)\\
 \A^N,\ (b_i^c)=q & \max\sum_P\cm(P)=L(q)&\max\sum_P r_P\deg Z_P=L(q)\\
 \PP^N,\ (a_i)=q & \max\sum_P c(P)=R(q)&\max\sum_P r_P\deg Z_P=D(q)
\end{array}
\]
For each row a single perverse sheaf attains both maxima. In the first two rows it also attains the maximum \(L(q)\) for the other type of cohomology on the whole affine space.
\end{theorem}

For instance, with \(q=(1,0,2)\) the two affine maxima are both \(5\). Prescribing the same sequence on projective space gives maxima \(17\) and \(9\). The zero in the middle is allowed because restriction to a hyperplane can have vanishing total cohomology even when a further section does not.

\begin{proof}
\emph{Affine upper bounds.} Use either the ordinary entries throughout \eqref{e:flag} or the compactly supported entries throughout. Both choices give the weights \(1,2,\ldots,2\).

\emph{Projective upper bounds.} Choose a general hyperplane at infinity, with affine complement \(j\), and put \(D^\circ=j^*D\). Each \(P^\circ\) is simple because its support meets this open densely and intermediate extension restricts to intermediate extension. Restriction to an open is perverse exact. The affine flag may be chosen so its projective closures and their sections at infinity give the general values simultaneously. Indeed, in the parameter space of pairs consisting of a hyperplane at infinity and a transverse projective flag, each required general value holds on a dense open by dominance. Project the common open first to the hyperplane parameter, then choose the successive affine sections in the remaining open as above.

Localization gives
\[
 a_i(P)\le a_{i+1}(P)+b_i^c(P^\circ),
 \qquad b_i^c(A^\circ)\le a_i(A)+a_{i+1}(A).
\]
It follows that \(c(P)\le\sum_i b_i^c(P^\circ)\le\sum_{j=0}^m(j+1)w_j(P^\circ)\). By \eqref{e:wi} and \eqref{e:wbound}, writing \(a_i=a_i(A)\), we obtain
\begin{align*}
 \sum_P c(P)&\le\sum_{j=0}^m(j+1)(a_j+2a_{j+1}+a_{j+2})\\
            &=a_0+\sum_{j=1}^m4j\,a_j\le(2m^2+2m+1)c(A).
\end{align*}
The degree of each support is unchanged on passing to this affine chart. For the weighted degrees, use \(\sum_j w_j(A^\circ)\) with no weights. For \(m\ge1\) this gives at most \(a_0+3a_1+4\sum_{j=2}^m a_j\le4m c(A)\). For \(m=0\) the bound is \(a_0\).

\emph{Affine equality cases.} Work first in \(\A^m\). Let \(L_k=\A^k\) be the span of the first \(k\) axes, with \(L_0\) the origin. Put \(F_0=\Lambda_{L_0}\). For \(1\le k\le m\), set \(D_k=L_k\cap\{x_k=1\}\) and let \(F_k\) be the extension by zero of \(\Lambda[k]\) from \(L_k\setminus D_k\). All objects are pushed forward to \(\A^m\). The localization triangle gives a perverse short exact sequence
\[
        0\longrightarrow\Lambda_{D_k}[k-1]\longrightarrow F_k
              \longrightarrow\Lambda_{L_k}[k]\longrightarrow0.
\]

For \(i<k\) the section of the pair \((L_k,D_k)\) is an affine space of dimension \(k-i\) with a hyperplane. Restriction on ordinary cohomology is an isomorphism. The compactly supported groups on the two spaces are concentrated in different degrees. Thus \(F_k\) contributes \(0\) to \(b_i\) and \(2\) to \(b_i^c\). At \(i=k\) both contributions are one, and for \(i>k\) both vanish. Put \(F(q)=\bigoplus_{k=0}^m F_k^{\oplus q_k}\). Then
\begin{equation}\label{e:sharp}
 b_i(F(q))=q_i,\qquad b_i^c(F(q))=q_i+2\sum_{k>i} q_k.
\end{equation}
There are \(L(q)\) affine linear factors counted with multiplicity, all of complexity, rank and degree one. This gives the first row. Verdier duality and successive applications of \eqref{e:purity} interchange the two sequences for \(\DD F(q)\), giving the second row.

\emph{Projective equality cases.} Take the fixed standard chart \(j:\A^m\hookrightarrow\PP^m\) and \(A=j_!\DD F(q)\). General projective sections meet the chart in general affine sections. Extension by zero commutes with restriction, so properness gives \(a_i(A)=b_i^c(\DD F(q))=q_i\). The chart here need not be general relative to \(A\).

Since \(j_!\) is perverse exact, it suffices to count the factors contributed by each affine linear factor of \(\DD F(q)\). A shifted constant on an affine \(t\)-plane, \(t>0\), contributes the shifted constants on its projective closure and on its hyperplane at infinity, up to twists, by localization. Their complexities are \(t+1\) and \(t\). A point contributes only one factor. Consequently the contribution of \(j_!\DD F_k\) to the two sums is
\[
    (1,1)\quad(k=0),\qquad (4,3)\quad(k=1),\qquad
    (4k,4)\quad(k\ge2).
\]
Here the two affine dimensions for \(k\ge1\) are \(k\) and \(k-1\). Coincident supports at infinity are counted with multiplicity. Summation gives the last row. A closed linear pushforward preserves the calculations in every ambient dimension \(N\ge m\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:comparison}]
Apply each row with every entry bounded by the maximum of its sequence. For equality choose \(q_i=1\) for \(0\le i\le m\). In the affine examples the smaller of the two maxima is one, by \eqref{e:sharp}. In the projective example \(R(q)=2m^2+2m+1\) and \(D(q)=\max\{1,4m\}\).
\end{proof}

\section{The degree estimate and ordinary cohomology}

\begin{proof}[Completion of Theorem~\ref{t:open} and proof of Corollary~\ref{c:ordinary}]
Take \(A\) to be the constant sheaf on \(V_{\lk}\) pushed forward to \(\A^N\). The empty case is immediate. Every member of \(\cM(V)\) occurs among the \(Z_P\) by \eqref{e:intrinsic}. For the affine section of ambient dimension \(s=N-i\), the same degree bound \(d\) applies to its defining equations. Set
\[
 C_0=1,\qquad C_s=3^{s+1}\binom{2s}{s}(2d+1)^s\quad(s\ge1).
\]
By Wan and Zhang \cite[Corollary~1.1.4]{WZ}, \(b_i^c(A)\le C_{N-i}\). Theorem~\ref{t:flag} yields the more precise bound
\begin{equation}\label{e:bin}
 \max\left\{\cm(A),\sum_P r_P\deg Z_P\right\}
        \le C_N+2\sum_{s=0}^{N-1}C_s.
\end{equation}
Put \(D=24d+12\). For \(s\ge1\), the ratio \(\binom{2s}{s}/4^s\) starts at \(1/2\) and decreases, since its successive quotient is \((2s+1)/(2s+2)\). Hence \(C_s\le\frac32D^s\), also for \(s=0\). As \(D\ge36\), the right side of \eqref{e:bin} is bounded by
\[
             \frac32 D^N\left(1+\frac{2}{D-1}\right)<2D^N.
\] This proves both assertions.
\end{proof}

Zhang's ordinary bound is \(2(N+1)^{2N+1}(d+1)^N\) \cite[Theorem~2]{Zhang}. The gain here concerns the dependence on \(N\). Either estimate can be smaller for particular parameters. A product of \(N\) sets of \(d\) distinct geometric points has ordinary Betti sum \(d^N\) and \(d^N\) maximal supports for the identity. The estimate for cohomology applies to the closed set. On the affine line with \(t\) points removed, the ordinary Betti sum is \(t+1\).

\begin{corollary}\label{c:milnor}
In characteristic zero one can replace \(B(N,d)\) in Theorem~\ref{t:open} by
\[
                  2+2\sum_{s=1}^N d(2d-1)^{2s-1}.
\]
\end{corollary}
\begin{proof}
Use the ordinary entries in \eqref{e:flag}. For \(s\ge1\) the real and imaginary parts of the equations on a complex section give equations of degrees at most \(d\) in \(2s\) real variables. Milnor's estimate \cite[Corollary~1]{Milnor} bounds the ordinary Betti sum by \(d(2d-1)^{2s-1}\). One can use comparison after descending the equations and the chosen flag to a finitely generated field and embedding it into \(\C\). Invariance under algebraically closed field extension follows for compact supports by base change and for ordinary cohomology by duality. The zero-dimensional ambient section costs at most one.
\end{proof}

\subsection{A sharp estimate using only ordinary sections of a closed set}

There is a small improvement in \eqref{e:comparison} when \(A\) is the constant sheaf of a closed set. It also gives examples where contributions from intersections cannot be ignored in estimating the full collection of supports.

\begin{proposition}\label{p:closed}
Let \(V\) be a nonempty affine closed set of dimension \(m\) over an algebraically closed field. For \(A=\Lambda_V\) extended to the ambient affine space and \(M=\cx(A)\),
\[
  \max\left\{\cc(A),\,\sum_P r_P\deg Z_P\right\}
             \le 1+(2m+1)(M-1).
\]
For all integers \(m\ge0\) and \(M\ge1\), equality in both entries is possible in \(\A^{m+1}\).
\end{proposition}
\begin{proof}
At every step \(i<m\) the two sections are nonempty and the restriction on \(H^0\) has rank at least one. The total dimension of the cohomology of a cone is the sum of the two totals minus twice the sum of the ranks of the maps on cohomology. Applied to the ordinary restriction, this gives \(w_i(A)\le b_i+b_{i+1}-2\) for \(i<m\). The last step costs at most \(M\), giving \(2m(M-1)+M\) in \eqref{e:flag}.

For \(m=0\) take \(M\) points. For \(m\ge1\) put \(n=m+1\), take the hyperplane \(H_1=\{x_2=0\}\) in \(\A^n\), and choose \(2(M-1)\) distinct scalars \(a_j,b_j\) in pairs. For each pair adjoin to \(H_1\) the spaces given by
\[
 \begin{array}{ll}
 H_0^j:& x_1=a_j,\\
 H_t^j:& x_1=b_j,\quad x_2=\cdots=x_{t-1}=1,\quad x_{t+1}=0
                        \quad(2\le t<n),\\
 H_n^j:& (b_j,1,\ldots,1).
 \end{array}
\]
The string of equations set equal to one is empty for \(t=2\). Only consecutive members of the chains \(H_0^j,H_1,H_2^j,\ldots,H_{n-1}^j\) meet, with \(H_1\) common to the chains. For \(n=2\) a chain ends at \(H_1\). The points \(H_n^j\) are isolated. All nonempty pairwise intersections are distinct and there are no triple intersections.

A general affine \(s\)-plane for \(2\le s\le n\) meets the chains through level \(s-1\) in a connected tree of affine spaces and meets the \(M-1\) spaces at level \(s\) in isolated points. Indeed the intersection of consecutive levels \(t-1,t\) has codimension \(t+1\), including \(t=1\). A general line meets the \(M\) hyperplanes in \(M\) points. Resolve the constant sheaf by the direct sum over components followed by the direct sum over pairwise intersections, with the difference of restrictions as differential. Stalkwise exactness follows from the absence of triple intersections. For ordinary cohomology only degree zero survives on each affine space. The differential there is the incidence map of a forest with \(M\) components, hence is surjective with kernel of dimension \(M\). A general ambient point misses \(V\).

On the full union, each component and intersection contributes one to the compactly supported sum, since restriction from an affine space to a proper affine subspace is zero on compactly supported cohomology in every degree. There are \(1+n(M-1)\) components and \((n-1)(M-1)\) intersections. In the Grothendieck group of the perverse heart the same resolution gives, up to signs, the distinct shifted constant simple classes of these spaces. Each must occur at least once, so the upper bound forces equality for the weighted degrees as well.
\end{proof}

\section{Frobenius and the least controlling field}\label{s:frob}

The number field assertion below is the rational case of \cite[Proposition~4.1]{LiObs}. We include the proof to specify which exceptional primes may depend on the open. We use arithmetic Frobenius. Whenever the support factors through a finite quotient, Frobenius denotes the conjugacy class in that quotient at an unramified prime.

\begin{proposition}\label{p:frob}
For a finite-type scheme \(U/\F_q\) and all sufficiently large \(a\),
\[
       U(\F_{q^a})\ne\varnothing
         \quad\Longleftrightarrow\quad \Frob_q^a\in\cC_{\F_q}(U).
\]
Let \(U/\Q\) be of finite type and \(\mathcal U\) a model of finite type over \(\Z[1/b]\) for some positive integer \(b\). Outside a finite set of primes, for every \(a\ge1\),
\begin{equation}\label{e:frob}
       \mathcal U(\F_{p^a})\ne\varnothing
         \quad\Longleftrightarrow\quad\Frob_p^a\in\cC_\Q(U).
\end{equation}
In the latter test one may use any finite Galois quotient determining the support, at primes unramified in that quotient and outside the exceptional set for \eqref{e:frob}.
\end{proposition}
\begin{proof}
Partition the geometric reduction into finitely many nonempty geometrically integral locally closed strata permuted by Galois. For example, take the disjoint smooth opens of the components away from all other components and continue on the closed complement. A fixed scheme point lies in a stable stratum by uniqueness. Conversely, the generic point of a stable stratum is fixed.

Every orbit of strata descends to a locally closed piece mapping to the finite \'{e}tale scheme of its labels with geometrically integral fibers. Indeed the strata at each stage are open and closed in their union, and the piecewise constant map is equivariant. Nilpotents can be removed throughout. Over a finite field a stratum fixed by \(\Frob_q^a\) descends to \(\F_{q^a}\). Lang--Weil \cite{LW} gives a point for large \(q^a\), uniformly over this finite list of descended strata. A rational point always gives a stable stratum.

Over \(\Q\), first use a common splitting field of the labels. Spread out the partition and the morphisms to the finite \'{e}tale schemes after removing finitely many primes. Disjointness and exhaustion persist since the images of the exceptional constructible loci miss the generic point of the base. After further shrinking, the fibers over the labels are nonempty and geometrically integral of the indicated dimensions by constructibility \cite{EGA}. For a model with nilpotents one spreads out the reduction as a closed subscheme with the same underlying space after shrinking. The labels over \(\F_{p^a}\) are precisely those fixed by \(\Frob_p^a\). A fiber of dimension zero over such a label is a point. In positive dimension use a fixed finite collection of affine charts of bounded presentation and the uniform Lang--Weil estimate \(Q^e+O(Q^{e-1/2})\) on a nonempty chart of dimension \(e\) over the field of size \(Q=p^a\). Since \(Q\ge p\), one exclusion suffices for all \(a\). Passing to a common Galois extension compares any two determining quotients, excluding also the ramified primes.
\end{proof}

Inversion preserves the fixed-point condition. For an open \(U\subseteq V\) over \(\F_q\), let \(d_j\) be the cycle lengths of \(\Frob_q\) on the members of \(\cM(V)\) meeting \(U_{\overline{\F}_q}\). Then the set of \(a\ge1\) with \(U(\F_{q^a})\ne\varnothing\) differs from \(\bigcup_j d_j\Z_{>0}\) by a finite set. Over \(\Q\), Chebotarev \cite{Neukirch} shows that equality of the answers at almost all primes with \(a=1\) already forces equality of the supports. One applies the theorem to the symmetric difference in a common finite quotient.

\subsection{Two costs of a fixed-point test}

Let \(C\subseteq G\) be a nonempty fixed-point set in the following sense. The finite group \(G\) acts on a finite set \(\Omega\) and \(C=\{g:\Omega^g\ne\varnothing\}\). The subgroup
\[
                      N_C=\{h\in G:Ch=C\}
\]
is normal since \(C\) is conjugation invariant. A quotient determines membership in \(C\) exactly when its kernel is contained in \(N_C\). Consequently, if the action comes from a Galois extension \(L/\Q\), its least controlling field is \(L^{N_C}\). This field is independent of the presenting quotient. In any common finite Galois group mapping onto \(G\), the translation stabilizer of the inverse image is exactly the inverse image of \(N_C\). Here and below all fields are taken in a fixed algebraic closure.

Pass to the minimal quotient and again write \(G,C\) for the resulting pair. For a subgroup \(H\) write \(H^G=\bigcup_{g\in G}gHg^{-1}\). Set
\begin{align}
 \kappa(C)&=\min\left\{\sum_j [G:H_j]:\ C=\bigcup_j H_j^G\right\},\label{e:kappa}\\
 \beta(C)&=\max_{g\in C}\ \min_{g\in H\le G,\ H\subseteq C}[G:H].\label{e:beta}
\end{align}
Cyclic subgroups suffice for existence of covers since \(C\) is closed under powers \cite[Lemma~7.19]{Serre}. Equivalently \(\beta\) is the smallest possible largest orbit size in a cover. In one direction take the orbit witnessing each \(g\), and in the other take the minimizing subgroup for each \(g\).

\begin{proposition}\label{p:cost}
Fix a continuous surjection \(\pi:\Gamma_{\Q}\twoheadrightarrow G\) to the minimal quotient above. The support in \(\Gamma_{\Q}\) is \(\pi^{-1}(C)\). Then \(\kappa(C)\) is the least degree of a finite \'{e}tale scheme over \(\Q\) with this support, allowing arbitrary splitting fields. It is also the least degree of a nonzero polynomial in \(\Z[T]\) giving the same set of primes of solubility up to finite error. For a nonempty \(\Q\)-open \(U\subseteq V\) as in Theorem~\ref{t:open}, take \(\pi\) to be the minimal quotient for \(\cC_\Q(U)\) and \(C\) its image there. Write \(L_U\) for the least controlling field. Then
\begin{equation}\label{e:bounds}
 \beta(C)\le\kappa(C)\le\#\{Z\in\cM(V):Z\cap U_{\ol\Q}\ne\varnothing\}
 \le B(N,d),\qquad [L_U:\Q]\le\kappa(C)! .
\end{equation}
A single Galois extension of degree at most \(B(N,d)!\) contains \(L_U\) for every such \(U\).
\end{proposition}
\begin{proof}
The transitive set \(G/H\) gives precisely \(H^G\). For a competing finite \'{e}tale scheme, work in a common group \(G'\twoheadrightarrow G\). Projecting each stabilizer \(H'\) to \(H\) does not increase its index. The projected conjugate unions cover \(C\) exactly, since the original union was the inverse image of \(C\). Conversely a cover gives the required disjoint union of transitive sets, hence a finite \'{e}tale scheme.

A product of number fields admits an integral generator, by taking integral primitive elements and translating to make the minimal polynomials pairwise distinct. Their product has degree equal to the dimension of the algebra. Conversely take the squarefree part of a competing polynomial over \(\Q\) and use \eqref{e:frob} and Chebotarev. A constant cannot represent a nonempty support up to finite error.

For \eqref{e:bounds} use the retained set from Theorem~\ref{t:open}. Every covering action of the minimal quotient is faithful. Indeed, its kernel is contained in the translation stabilizer of \(C\), which is trivial in this quotient. Thus an optimal cover embeds \(\Gal(L_U/\Q)\) into \(S_{\kappa(C)}\). The action on the entire \(\cM(V)\) gives a common splitting field for all retained sets.
\end{proof}

\begin{corollary}\label{c:exact}
For any finite-type \(\Z\)-model of such a nonempty \(U\), the least polynomial degree remains \(\kappa(C)\) if agreement is required at \emph{every} prime for \(\F_p\)-points.
\end{corollary}
\begin{proof}
Start with a polynomial \(h\) of least degree up to finite error, translating so that \(h(0)\ne0\). Use Serre's adjustment \cite[Lemma~7.18]{Serre}. To include \(p\), replace \(h\) by \(ph\). To exclude it, put \(e=v_p(h(0))\) and replace \(h(T)\) by \(p^{-e}h(p^{e+1}T)\). This is integral with nonzero constant reduction at \(p\). At every other prime both changes preserve solubility by invertible scaling. Neither changes the degree or makes the constant coefficient zero. Repeat for the finite list of exceptions.
\end{proof}

The adjustment concerns prime fields. No common set of exceptional primes is asserted for the opens of \(V\). For instance, on the integral affine line the open \(D(x^p-x)\) has no \(\F_p\)-point although its generic fiber has full Galois support.

\section{Growth of the two costs for matroids}\label{s:mat}

\subsection{A family attaining the factorial bound}

For \(h\ge2\) put \(f_h(T)=T^h-T-1\). By Selmer's irreducibility theorem and the Galois group theorem of Nart--Vila and Osada \cite{Selmer,NV,Osada,Conrad}, its roots have Galois group \(S_h\) in the natural action. Write \(C_h\) for the permutations with a fixed letter.

\begin{lemma}\label{l:symmetric}
The translation stabilizer of \(C_h\) is trivial, and \(\beta(C_h)=\kappa(C_h)=h\).
\end{lemma}
\begin{proof}
Every subgroup \(H\subseteq C_h\) is intransitive. Otherwise its mean number of fixed letters would be one by orbit counting, whereas every element fixes at least one and the identity fixes \(h\). The normal subgroup \(N_{C_h}\) lies in \(C_h\) since the identity belongs to \(C_h\). Its orbits give an \(S_h\)-invariant partition of the letters, hence must be singletons. Thus \(N_{C_h}=1\). A proper nonempty \(H\)-orbit of size \(u\) gives
\([S_h:H]\ge\binom hu\ge h\). One point stabilizer covers \(C_h\) by conjugacy and has index \(h\).
\end{proof}

Already in \(\A^N_\Q\), for \(N\ge1,\ d\ge2\), consider
\[
 X_{i+1}=X_i^d\quad(1\le i<N),\qquad X_N^d=X_1+1.
\]
Elimination gives exactly \(f_{d^N}(X_1)=0\). Thus the two costs equal \(d^N\) and the least field has degree \((d^N)!\). The factorial in Proposition~\ref{p:cost} can be attained at the same time as the correct power of \(d\).

\subsection{The upper bound without a dimension hypothesis}

Let \(M\) have rank \(r\) and \(n'\le n\) labeled elements. A representation over a field is an \(r\times n'\) matrix whose independent column sets are the independent sets of \(M\). Choose a basis and make its columns the identity. In any other column, the nonzero positions are determined by which basis exchanges give bases, by Cramer's rule. Set a loop column to zero and scale the first prescribed nonzero entry of every other column to one. The remaining entries give at most \((r-1)(n-r)\) variables.

The vanishing of the nonbasis maximal minors defines a closed set \(V\) of defining degrees at most \(r\). The basis minors select an open \(U\), which has a point over a field exactly when \(M\) is representable there. Indeed the basis sets of a full rank matrix determine its entire matroid. These formulas work over \(\Z\). If \(M\) is representable in characteristic zero then \(U_\Q\) is nonempty, so Proposition~\ref{p:cost} gives
\begin{equation}\label{e:matupper}
 \beta_M\le\kappa_M\le 2(24r+12)^{(r-1)(n-r)},\qquad
                     [L_M:\Q]\le\kappa_M!,
\end{equation}
where \(\beta_M=\beta(\cC_\Q(U_\Q))\) in the minimal quotient. The normalization imposes no finiteness or smoothness condition on the representation space.

\subsection{Three new points for each squaring}

Encoding arithmetic by projective incidences is classical \cite{KPY}. Cartwright \cite[Definition~5.1 and Theorem~5.3]{Cartwright} gives quantitative rank-three universality in terms of elementary monic presentations. For a system of field operations and tests, the transfer in \cite[Proposition~4.1]{LiMat} already gives a linear size bound for \(k\) squarings, with a field-size cutoff. Here a direct construction gives the exact size of our family and its three-connectivity. We make no claim that three labels per squaring are necessary.

\begin{proposition}\label{p:construct}
For each \(k\ge1\) there is a simple three-connected rank-three matroid on \(3k+9\) elements with support \(C_{2^k}\). Over any characteristic-zero field it is representable exactly when \(f_{2^k}\) has a root.
\end{proposition}
\begin{proof}
Take a real root \(x\in(1,2)\) of \(f_{2^k}\). In the affine chart \(z=1\) of the projective plane take the frame
\[
 O=(0,0),\quad I=(1,0),\quad J=(0,1),\quad U=(1,1).
\]
The frame forces the three points
\[
 H=OI\cap JU=[1:0:0],\quad V=OJ\cap IU=[0:1:0],\quad
 D=IJ\cap HV=[1:-1:0].
\]
Start with \(A_0=(x,0)\). For \(i=0,\ldots,k-1\), given \(A_i=(t,0)\), add
\begin{equation}\label{e:square}
 B_i=A_iD\cap OJ=(0,t),\qquad
 C_i=A_iJ\cap HV=[t:-1:0],\qquad
 A_{i+1}=B_iC_i\cap OI=(t^2,0).
\end{equation}
Indeed the last line through \(B_i\) has direction \((t,-1)\). Finally add \(P=A_0V\cap JU=(x,1)\). Collinearity of \(P,D,A_k\) is precisely \(x^{2^k}=x+1\).

Take the full vector matroid of this actual configuration. All labels are distinct, since the successive powers \(x^{2^i}\) are strictly increasing and greater than one. There are \(7+1+3k+1\) points. The two lines \(OI\) and \(OJ\) each contain at least four marked points. To cover the configuration by two lines would force both these lines, yet \(D\) belongs to neither. This excludes a coloop and any partition into two parts of rank two. Since the matroid is simple of rank three, it is three-connected.

In every representation the frame remains a frame and can be normalized as above. The input is a finite point of \(OI\) since it differs from \(H\). The intersections are forced in succession, since the defining lines are distinct in the original configuration and the matroid records this. The final incidence forces the root equation.

Conversely, mapping the number field \(\Q(x)\) into any characteristic-zero field via any root preserves all ranks. To identify the support directly, take a scheme point \(z\) of the geometric realization space fixed by \(\sigma\in\Gamma_{\Q}\). The induced automorphism of \(\kappa(z)\) extends \(\sigma\) and fixes the entries of the universal normalized matrix evaluated at \(z\), since these coordinate functions are defined over \(\Q\). The unique projective normalization of the labeled frame therefore gives a fixed value \(x_z\) for the first coordinate of \(A_0\). It is a root of \(f_{2^k}\) and lies in \(\ol\Q\), since the polynomial splits there. Conversely a fixed root gives a fixed point by the construction and the column normalization. Thus the support is the inverse image of \(C_{2^k}\) under the action on the roots.

For reduction modulo primes the coordinates lie in \(\Z[x]\). Exclude the primes dividing the discriminant and the norms of the finitely many nonzero maximal minors. Every remaining root in any finite field then gives the same zero and nonzero minors, by evaluation. The incidence argument forces a root in the reverse direction in every characteristic.
\end{proof}

\begin{example}\label{ex:seven}
Excluding only ramified primes would fail here. For \(k=2\) the discriminant is \(-283\), yet the unique root modulo \(7\) is \(3\). This gives \(A_1=(2,0)\), collinear with \(U,D\). The corresponding minor in characteristic zero is, up to sign, \(x^2-2\ne0\). The matroid therefore has no representation over \(\F_7\).
\end{example}

\begin{proof}[Proof of Theorem~\ref{t:mat}]
First adjoin \(r-3\) coloops to the configuration, each in a new independent direction. Then adjoin two points successively, each avoiding the spans of all subsets of rank less than \(r\) of the existing configuration. These choices exist over the infinite root field. With \(E\) the old set including the coloops and \(e,f\) the new points, the resulting rank function is
\[
        r'(S)=\min\{r,\,r_E(S\cap E)+|S\cap\{e,f\}|\}.
\]
All fields of characteristic zero containing a root still yield representations, and deletion recovers the forced equation. At a fixed scheme point, choose three independent old columns as a basis of the original plane and perform the same frame normalization in their span. This again recovers a fixed root. Conversely we may choose the new columns in \(\Q(x)\), so a fixed root still gives a fixed realization. The support is unchanged.

This matroid is simple and has no coloop. For a partition into two parts of size at least two, if one part has full rank the other has rank at least two. Otherwise their ranks add to at least \(r+2\) by the formula and subadditivity on \(E\). This proves three-connectivity. The size is \(3k+r+8\), and Lemma~\ref{l:symmetric} gives
\[
           \beta_M=\kappa_M=2^k,\qquad [L_M:\Q]=(2^k)!.
\]
For \(r>3\) take \(k=\lfloor(n-r-8)/3\rfloor\) for large \(n\). For \(r=3\) the original matroid already suffices with \(k=\lfloor(n-9)/3\rfloor\). Together with \eqref{e:matupper} and Stirling's formula this proves the theorem and the same single-exponential growth for \(\max_M\beta_M\).
\end{proof}

\section{What changes for a subgroup?}\label{s:group}

The trace argument concerns a single automorphism. For a subgroup \(\Pi\le\G\), a fixed scheme point means one point fixed by all its elements. Equivalently, there is a common stable irreducible closed subvariety. This distinction occurs in arithmetic descent. For instance, over a perfect field \(K\) a \(\Gamma_K\)-stable geometrically irreducible subvariety descends and gives a point over a regular extension of \(K\), by taking its function field. Conversely the closure of the image of a point over a regular extension has a regular function field, so its geometric generic point is fixed.

The minimal collection \(\cM(V)\) for individual elements can already be too small for a curve. Take the six coordinate axes in \(\A^6\) and descend them to \(\Q\) using a biquadratic extension with group \(G\). Permute the axes by the disjoint union of the three two-element sets \(G/H\) for \(|H|=2\). Every element fixes an axis, so the origin is never maximal for one element. The whole group fixes the origin but no axis.

We now test the larger collection \(\cS_\ell(V)\) from Section~\ref{s:trace}. The following threshold concerns this specific collection. Closures of the strata of a Galois-stable partition into geometrically integral pieces would give a qualitative subgroup test in every dimension.

\begin{theorem}\label{t:group}
Let \(k\) be perfect, \(\dim V\le2\) and \(\Lambda=\overline{\Q}_\ell\) with \(\ell\) invertible in \(k\). For any \(\Pi\le\G\) and any open \(U\) of \(V_{\lk}\) stable under \(\Pi\), one has
\begin{equation}\label{e:group}
    |U|^\Pi\ne\varnothing
    \quad\Longleftrightarrow\quad
    \exists Z\in\cS_\ell(V)^\Pi\quad Z\cap U\ne\varnothing .
\end{equation}
There is a geometrically connected reduced threefold \(V\subseteq\A^{21}_{\Q}\) defined by \(130\) homogeneous quadrics, with \(0\in V(\Q)\) and \(\cS_\ell(V)^{\Gamma_{\Q}}=\varnothing\) for every \(\ell\).
\end{theorem}

\subsection{The low-dimensional case}

In the complex analytic setting, Hepler \cite[Theorem~5.1]{Hepler} relates the weight-zero contribution on a parameterized surface to the normalization fiber and local monodromy. Here an incidence graph records the branch data equivariantly. We use characteristic zero for the coefficient field when taking invariants of finite permutation groups.

\begin{proof}[Proof of \eqref{e:group}]
The reverse implication uses the generic point. In the forward direction, put \(X=(V_{\lk})_{\rm red}\). Choose a fixed point \(x\in U\) with closure \(Z\) of largest possible dimension. Every generization stays in \(U\), so no proper generization of \(x\) is fixed. Each component of \(X\) is a simple support, by restriction to its smooth open away from the other components. We are done if \(Z\) is a component. Otherwise at least two components pass through \(x\), since a unique one would be stable.

Let \(\nu:Y\to X\) be the finite map from the disjoint union of the normalizations of the components. Consider
\begin{equation}\label{e:norm}
       0\longrightarrow\Lambda_X\longrightarrow \nu_*\Lambda_Y
          \longrightarrow\cD\longrightarrow0 .
\end{equation}
The stalk of \(\cD\) is the space of functions on the geometric fiber modulo constants. Its support has dimension at most one, and \(\cD_{\bar x}\ne0\).

If \(Z\) is a curve, shrink around \(x\) away from the other components of the support of \(\cD\), their intersections and the exceptional points of the local systems. There \(\cD\) is a nonzero local system on the smooth part of \(Z\), pushed forward by a closed immersion. All components through \(x\) are surfaces, smooth on their normalizations near the points over \(x\). Hence \(\pH^1(\nu_*\Lambda_Y)=0\) there by exactness of finite pushforward on perverse sheaves. Thus \(\pH^1\cD\) injects into \(\pH^2\Lambda_X\) locally, forcing the support \(Z\). Here we use that restriction to an open is perverse exact and takes a simple object to a simple object or zero.

It remains to consider a closed point \(x\). Suppose that the point support is absent for \(\Lambda_X\). The terms \(\pH^a(\nu_*\Lambda_Y)\) for \(a\le1\) have no point constituent at \(x\). Indeed the normalized curve components are smooth and their shifted constants have finite pushforwards that are intermediate extensions, since finite pushforward commutes with both extensions from an open by base change and duality. On a normal surface the constant sheaf shifted by two is perverse. For the cosupport condition at a closed point, the required vanishing in local degrees zero and one follows from connectedness and nonemptiness of the punctured strict localization. The strict local ring is a normal local domain. In codimension one the required degree-zero vanishing follows since there are no sections supported on a proper closed subset. These arguments apply after discarding components missing \(x\).

In the exact sequence
\[
 \pH^a(\nu_*\Lambda_Y)\longrightarrow\pH^a\cD
             \longrightarrow\pH^{a+1}\Lambda_X\qquad(a=0,1)
\]
neither outer term has a point constituent at \(x\). Hence the middle term has none. These are the only possible degrees for a sheaf with support of dimension at most one. Shrink around \(x\) so that away from \(x\) this sheaf is lisse on disjoint smooth curves and zero elsewhere. Then \(\cD[1]\) is perverse, since every other perverse cohomology object would be supported at \(x\). It has no subobject supported there. For the inclusions \(i:\{x\}\hookrightarrow X\) and \(j:X\setminus\{x\}\hookrightarrow X\), this gives \(Ri^!\cD\) in degrees at least two. The localization triangle now gives
\begin{equation}\label{e:branch}
                    \cD_{\bar x}\ \simeq\ (j_*j^*\cD)_{\bar x}.
\end{equation}

Here is the consequence for the branches through \(x\). Let \(S\) be the strict localization at \(x\) and \(I\) the set of points in the normalization fiber. The finite scheme \(Y\times_X S\) splits into local factors indexed by \(I\). On the punctured \(S\), the support of \(\cD\) is a finite set \(W\) of closed points, since its dimension before puncturing is at most one. For \(w\in W\) let \(O_w\) be the orbits of the residue Galois group on the geometric fiber of the normalization there. These orbits correspond canonically to the points of the finite fiber over \(\kappa(w)\), even for inseparable residue extensions, since purely inseparable extensions give no additional geometric points. Each orbit \(e\) lies in one local factor \(i(e)\in I\). Draw a bipartite multigraph on \(I\sqcup W\) with an edge from \(w\) to \(i(e)\) for every such \(e\).

With characteristic-zero coefficients, invariants of these finite permutation actions are exact by averaging. Thus \eqref{e:branch} reads
\[
  \Lambda^I/\Lambda\ \xrightarrow{\ \gamma\ }\
     \bigoplus_{w\in W}\Lambda^{O_w}/\Lambda,\qquad
  (a_i)\longmapsto\big((a_{i(e)})_{e\in O_w}\bmod\Lambda\big)_w .
\]
Indeed sections of this sheaf on the punctured scheme form the direct sum of the residue invariants and a function on \(I\) extends constantly along the local factors. For this graph \(G_x\) the coboundary is \((a,b)\mapsto(a_{i(e)}-b_w)_{w,e}\). Each \(w\) has an incident edge, so the map on the \(b_w\) alone is injective. Quotienting first by its image, then removing the diagonal constants in the source, gives \(\gamma\). Thus
\[
 \ker\gamma\simeq\widetilde H^0(G_x,\Lambda),\qquad
 \operatorname{coker}\gamma\simeq H^1(G_x,\Lambda).
\]
The isomorphism \eqref{e:branch} forces \(G_x\) to be a tree. Distinct orbits at the same pair of vertices must be kept as separate edges in this argument.

Since \(x\) is closed over \(\lk\), its residue field is separably closed. Thus we may take the ordinary henselization for \(S\). By functoriality of henselization and normalization, \(\Pi\) acts on this tree preserving both vertex types. The center of a finite tree is a vertex or an edge, and in the latter case both endpoints are fixed. A fixed vertex in \(I\) gives a stable component of \(X\) through \(x\). A fixed vertex in \(W\) maps to a fixed proper generization of \(x\) because the strict localization has just its closed point above \(x\). Both contradict maximality. This proves the required occurrence of the point support.
\end{proof}

\Needspace{8\baselineskip}
\subsection{An acyclic complex and a threefold}

\begin{proof}[Construction for the last assertion of Theorem~\ref{t:group}]
Use the \(A_5\)-complex of \cite[after Example~3.4]{OS}. Attach six pentagons to the complete graph on five vertices along the following orbit of cycles (dihedral stabilizer of order ten). For homology only, collapse the spanning tree of edges through vertex \(1\). In the cycle order
\[
                12345,\quad12453,\quad12534,\quad13254,\quad13425,\quad14235
\]
the boundary matrix, with columns oriented as \(23,24,25,34,35,45\), is
\[
 \begin{pmatrix}
 1&0&0&1&0&1\\
 0&1&0&0&-1&1\\
 0&0&1&1&-1&0\\
 -1&0&1&0&0&-1\\
 0&-1&1&1&0&0\\
 1&-1&0&0&1&0
 \end{pmatrix},\qquad \det=-1.
\]
The complex is integrally acyclic. Subdivide the original, uncollapsed cell complex barycentrically. The resulting complex \(\mathcal K\) has \(21\) vertices, \(80\) edges and \(60\) triangles, by counting chains of cells. It is a flag complex since pairwise comparable cells form a chain. No nonempty face is \(A_5\)-stable, since the action preserves the three dimensions of cells and fixes no cell.

Over \(\ol\Q\) form the union \(Y\) of the coordinate subspaces \(Y_\tau\) spanned by the vertices of the facets \(\tau\) of \(\mathcal K\). This reduced threefold is cut out by \(x_i x_j=0\) for nonedges. Indeed a monomial lies in the intersection of the coordinate ideals exactly when its support is not a face. The origin is fixed. It is the only nonempty \(A_5\)-stable irreducible closed subvariety, since the set of coordinates generically nonzero on such a subvariety is a stable face or is empty.

For related computations of multiplicities by intersection posets in local cohomology see \cite[Corollary~1.3]{AMGZ}. Here we check directly that the origin never occurs as a simple support of the constant complex. Resolve \(\Lambda_Y\) by the alternating complex of the closed cover by the facet spaces. Exactness on stalks is the augmented simplex computation on the set of facets containing the point. With \(I\) ranging over nonempty subfamilies of the facets, the spectral sequence is
\[
 E_1^{a,b}=\bigoplus_{|I|=a+1}\pH^b
       \left(\Lambda_{\bigcap_{\tau\in I}Y_\tau}\right)
       \quad\Longrightarrow\quad \pH^{a+b}(\Lambda_Y).
\]
Each intersection is a linear space and contributes a single simple object in the row of its dimension. The row \(b=0\) is the skyscraper at zero tensored with the relative simplicial cochains of \((\Delta,\mathcal N)\), where \(\Delta\) is the simplex on all facets and \(\mathcal N\) consists of the subfamilies with a common vertex. This is the nerve of the cover of \(\mathcal K\) by its facets. All nonempty intersections are simplices, so the simplicial nerve lemma gives \(H^*(\mathcal N;\Lambda)\simeq H^*(\mathcal K;\Lambda)\). As \(\Delta\) is a simplex and \(\mathcal K\) is acyclic, we obtain
\[
 E_2^{a,0}\simeq\delta_0\otimes H^a(\Delta,\mathcal N;\Lambda)
              \simeq\delta_0\otimes\widetilde H^{a-1}(\mathcal K;\Lambda)=0 ,
\]
where \(\delta_0\) is the skyscraper at the origin. All surviving terms are subquotients of sums of simple objects on positive-dimensional spaces. None can introduce a point constituent. This holds for every \(\ell\).

Let \(L/\Q\) be the splitting field of \(g=T^5+20T+16\) \cite[Example~4.40]{ConradA}. The discriminant is \(32000^2\). Modulo \(3\) the gcd with \(T^9-T\) is one, so \(g\) is irreducible. Modulo \(7\) it factors as
\[
      (T-4)(T-5)(T^3+2T^2+5T+5)
\]
with irreducible cubic. The Galois group lies in \(A_5\) and contains a five-cycle and a three-cycle. Its order is divisible by \(15\). An order-\(15\) subgroup would be cyclic, impossible here, and an index-two subgroup would contradict simplicity. Thus the group is \(A_5\).

Let \(\Gal(L/\Q)\) act semilinearly on \(L^{21}\) by the given permutation of coordinates and its field action on entries. Descend this space and the stable span of the \(\binom{21}{2}-80=130\) nonedge monomials. In rational bases the resulting quadrics generate the original ideal over \(L\). The threefold is reduced by descent and geometrically connected since all the planes contain the origin. This point is rational, yet no simple support is fixed by \(\Gamma_{\Q}\) for any \(\ell\).
\end{proof}

\Needspace{14\baselineskip}\begingroup\small
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.
\endgroup

\end{document}